\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor,needspace}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,
pdfauthor={Ziming Wang},pdftitle={The order of the stability exponent for projection bodies}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\sph}{S^{n-1}}
\newcommand{\op}{\mathcal C}
\newcommand{\dist}{d_{\mathrm H}}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em
\title{\bfseries The order of the stability exponent\\for projection bodies}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.25cm}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\begin{abstract}
We prove that the best inverse H\"older exponent for the projection body
operator has order $1/n$ in both distances of Bourgain and Lindenstrauss
\cite[discussion following Theorem~4]{BL}. For origin-symmetric convex bodies
in $\R^n$, $n\ge3$, between two fixed balls centered at the origin, the Hausdorff
distance is bounded by a constant times the $2(n-2)/((n-1)(3n-5))$ power of the
$L^2$ distance between the brightness functions. We localize a test for the
surface area measures to one component of a level set. The diameters of the
corresponding contact sets control both the smoothing error and a boundary
Sobolev estimate. An example excludes exponents greater than $2/(2n-1)$ for
$L^2$ data.
\end{abstract}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
How accurately do the volumes of all the orthogonal projections of a body
determine the body itself? Throughout, $K$ and $L$ are origin-symmetric convex bodies
with nonempty interiors in $\R^n$, $n\ge3$. The brightness of $K$ in direction $u$
is the $(n-1)$-dimensional volume $b_K(u)=|K\mid u^\perp|$. This is the
support function of the projection body $\Pi K$. Cauchy's projection formula
expresses $b_K$ as the cosine transform of the surface area measure $S_K$.
Injectivity on even measures and Minkowski uniqueness then recover $K$
\cite{Sch}. We seek a quantitative inverse.

Bourgain and Lindenstrauss \cite[Theorem~4]{BL} used the two distances
$$
 D(K,L)=\|\log h_K-\log h_L\|_\infty,\quad
 \widetilde D(K,L)=\inf_{T\in GL_n(\R)}D(TK,L).
$$
Here $h_K(u)=\sup_{x\in K}\langle x,u\rangle$. Thus $D\le t$ means $e^{-t}L\subset K\subset e^tL$. The second
distance is on linear equivalence classes.

They proved
\begin{align}
 D(K,L)&\le C_{n,\gamma} D(\Pi K,\Pi L)^\gamma
   \quad\text{if }D(\Pi K,\Pi L)\le1,\label{eq:D}\\
 \widetilde D(K,L)&\le C_{n,\gamma}
   \widetilde D(\Pi K,\Pi L)^\gamma
   \quad\text{for all }K,L,\label{eq:tilde}
\end{align}
for every $0<\gamma<2/[n(n+4)]$. In the discussion following their
theorem they asked whether the right order of the exponent is $1/n$.
We allow the constants to depend on dimension throughout.

Kiderlen \cite[Theorem~4]{Kid} obtained every positive exponent strictly
below $2/[n(n+1)]$ for the Hausdorff distance with $L^2$ brightness
data on a class with fixed inner and outer radii. The cosine transform
loses $(n+2)/2$ derivatives. A global inversion estimate followed by
stability for the Minkowski problem incurs two losses, each of which
depends on dimension. We instead test the surface area measures near
successive levels of the relative support difference, choosing a
different scale of inversion at each level.

\subsection{Main results}
Write
$$
 \alpha_n=\frac{2(n-2)}{(n-1)(3n-5)} .
$$
\begin{theorem}\label{thm:order}
Let $\gamma_n$ and $\widetilde\gamma_n$ be the suprema of admissible
exponents in \eqref{eq:D} and \eqref{eq:tilde}, respectively. Then
$$
 \alpha_n\le\gamma_n\le\widetilde\gamma_n\le\frac1{n-1}.
$$
Both inequalities \eqref{eq:D} and \eqref{eq:tilde} hold at $\alpha_n$.
\end{theorem}

Thus both suprema have order $1/n$. The upper bound comes from the
symmetric truncation of a cube recorded in \cite[Section~3]{Sheet}.
See also B\"or\"oczky, Machado and Ramos \cite[Example~3.4]{BMR} for
the one-vertex example. In particular the suggested value $2/3$ in
dimension three is already excluded. Our lower bound in that dimension
is $1/4$. The exact values of the suprema remain undetermined here.

Let $B$ be the unit ball and $\sigma$ the usual area measure on $\sph$.
Write
$$
 \delta=\dist(K,L)=\|h_K-h_L\|_\infty,\quad
 \eta=\|b_K-b_L\|_{L^2(\sigma)}.
$$
\begin{theorem}\label{thm:L2}
For $0<r<R$ and $rB\subset K,L\subset RB$ one has
\begin{equation}\label{eq:main}
 \delta\le C_{n,r,R}\,\eta^{\alpha_n}.
\end{equation}
\end{theorem}
In Proposition~\ref{prop:edge} we vary the profile of a cut along an edge
to keep the brightness difference in a thin band. For the same fixed
$r,R$ this excludes any power above $2/(2n-1)$ in \eqref{eq:main}.

\subsection{Organization}
Section~\ref{sec:smooth} treats inversion and obtains an initial
integral bound. In Section~\ref{sec:level} we differentiate the test along
a Minkowski segment and control its boundary variation. We restrict the
test to a single connected component. Large displacement of the contact
points on this component forces large variation on the boundary, whereas
small displacement makes the test nearly constant on small caps.
Section~\ref{sec:iter} combines the two estimates. Section~\ref{sec:metrics}
passes to the original distances, and Section~\ref{sec:ridge} treats the
obstruction for integral data.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $d=n-1$. Gradients and Hessians on the sphere are covariant.
We measure the diameter of a subset of Euclidean space by chordal distance.
\item $V$ denotes mixed volume. An entry $K[j]$ stands for $j$ successive
copies of $K$. We follow \cite{Sch} for mixed volumes and area measures.
\item Positive constants $c,C$ can change from line to line and depend
only on $n,r,R$ unless indicated. A fixed smoothing kernel can be chosen
once in each dimension. We write $a\lesssim b$ for $a\le Cb$ and $a\sim b$
for the two opposite inequalities.
\end{itemize}

\section{Smoothed tests and an initial estimate}\label{sec:smooth}
We first work between the two balls of Theorem~\ref{thm:L2}.
Both the body and its interpolation with another such body obey
the same radius bounds.

\subsection{Inversion against support functions}
Let $P_s$, $0<s\le1$, have kernel
$c_s\psi(|u-v|^2/s^2)$ on $\sph$, where $\psi$ is smooth, nonnegative,
positive near zero and supported in $[0,1)$ on the positive half-line.
Normalize each row to have integral one. Its derivatives of order
$j$ in the first variable have absolute integrals at most $C_j s^{-j}$
in either variable. This follows from the support condition,
$c_s\le C s^{-d}$ and differentiation in a finite system of charts.

\begin{lemma}\label{lem:cos}
Suppose $\varphi$ is the difference of two support functions of
compact convex sets in a fixed ball, and
$\|\varphi\|_\infty+\mathrm{Lip}(\varphi)\le G$, with $G$ bounded above.
With constants allowed to depend on these upper bounds,
\begin{equation}\label{eq:smooth}
 \left|\int P_s\varphi\,d(S_K-S_L)\right|
 \le C\eta \sqrt G\, s^{-d/2},\quad
 \|P_s\varphi-\varphi\|_\infty\le Gs.
\end{equation}
\end{lemma}
\begin{proof}
The second estimate follows from the Lipschitz bound. The spherical
cosine transform
$$
 \op\mu(u)=\frac12\int|\langle u,v\rangle|\,d\mu(v)
$$
satisfies $\op(S_K-S_L)=b_K-b_L$. Its constant multiplier is positive.
On harmonics of degree $2j\ge2$ its multiplier has absolute value
$$
 c_n\frac{\Gamma(j-1/2)}{\Gamma(j+(n+1)/2)}
$$
with $c_n>0$ independent of $j$. Indeed applying
$\Delta_{\sph}+n-1$ to the kernel gives equatorial area measure.
The normalized equatorial average has multiplier
$(-1)^j\Gamma((n-1)/2)\Gamma(j+1/2)/
(\sqrt\pi\,\Gamma(j+(n-1)/2))$ by the Funk--Hecke formula.
Dividing by $(n-1)-2j(2j+n-2)$ gives the asserted dependence on $j$.
The measure $S_K-S_L$ is even. Replacing the test by its even part
does not increase its Sobolev norm. On even functions the reciprocal
multipliers grow as $(1+j)^{(n+2)/2}$ by the gamma quotient.
Apply the inverse transform to the smoothed even test and move
the transform onto the measure. Cauchy--Schwarz bounds the first expression in \eqref{eq:smooth}
by $C_n\eta\|P_s\varphi\|_{H^{(n+2)/2}}$.

For a support function $h$ as above, $\nabla^2 h+hI$ is a positive
semidefinite matrix of measures. This follows by rotation averaging
from the smooth case. Its trace has total mass $d\int h\,d\sigma$.
Consequently $\|\nabla^2\varphi\|_{\rm TV}\le C$.
The same holds for $XY\varphi$ for any two standard rotation fields
$u_i\partial_j-u_j\partial_i$, since the first derivatives are bounded.
For $k\ge2$ the product of $k$ such fields applied to $P_s\varphi$
has $L^1$ norm at most $C_k s^{2-k}$. Indeed $P_s$ commutes
with the rotations, so we move the two innermost derivatives onto
$\varphi$ and integrate the remaining kernel derivatives.
The $L^\infty$ norm is at most $C_kG s^{1-k}$ by subtracting
$\varphi(u)$ under the differentiated integral. Thus the $L^2$ norm
is at most $C_k\sqrt G\, s^{3/2-k}$. These fields span every tangent space,
so local coordinate derivatives satisfy the same estimates on a
finite cover. The terms of order zero and one are $O(G)$ by averaging
the original function and its rotation derivatives. The spectral Sobolev
norm at any integer order $k$ is controlled by these derivatives, as one
sees by writing the Laplacian as the sum of squares of rotation fields. Interpolation between
integer Sobolev orders at least two yields
$\|P_s\varphi\|_{H^{(n+2)/2}}\le C\sqrt G\,s^{-d/2}$.
\end{proof}

\subsection{The interpolation of the two bodies}
For the main proof first assume smooth support functions with
$\nabla^2 h+hI$ positive definite. The bounds will be independent
of the curvature. Define
$$
 f=h_K-h_L,\quad K_t=(1-t)L+tK,\quad h_t=h_L+tf,\quad
 S_t=S_{K_t},\quad \mu=\int_0^1 S_t\,dt .
$$
Write $A_t=\nabla^2 h_t+h_tI$ and $C_t=\operatorname{cof}A_t$.
Then $dS_t=\det A_t\,d\sigma$. Pointwise, $\det A_t$ is a sum
of $t^j(1-t)^{d-j}$ with nonnegative coefficients, by reducing $A_0$
to the identity and diagonalizing $A_1$ by congruence. Hence
\begin{equation}\label{eq:comp}
 S_t\le C\mu\quad (0\le t\le1),\quad
 S_t\ge c\mu\quad (1/3\le t\le2/3).
\end{equation}
All total areas are uniformly bounded, for example by Cauchy's formula.

\begin{lemma}\label{lem:start}
For $0<\eta\le1$ we have
$$
 \int |f|\,d\mu\le C\eta^{1/(d+2)} .
$$
\end{lemma}
\begin{proof}
Let $\varepsilon_0=\eta^{2/(d+2)}$. Apply Lemma~\ref{lem:cos} with $s=\varepsilon_0$
to $h_K,h_L$, using the zero support function for the second summand.
Both integrals against $S_1-S_0$ are $O(\varepsilon_0)$, since
$\eta\varepsilon_0^{-d/2}=\varepsilon_0$ and both surface areas are bounded.
Using $\int h_K\,dS_L=n V(K,L[n-1])$ gives
$$
 V(K,L[n-1])=|K|+O(\varepsilon_0),\quad V(L,K[n-1])=|L|+O(\varepsilon_0).
$$
Minkowski's first inequality in both directions gives
$\left|\,|K|-|L|\,\right|\le C \varepsilon_0$ since both volumes stay in a fixed positive interval.
Indeed $|K|+O(\varepsilon_0)\ge |K|^{1/n}|L|^{1-1/n}$ gives
$|L|\le |K|+O(\varepsilon_0)$, and interchange gives the other inequality.
The derivative of $|K_t|$ at zero is
$n(V(K,L[n-1])-|L|)=O(\varepsilon_0)$. The chord and tangent bounds for
the concave function $|K_t|^{1/n}$ imply $|K_t|=|L|+O(\varepsilon_0)$
uniformly. By the fixed degree of the volume polynomial the derivative
$\int f\,dS_t$ is also $O(\varepsilon_0)$ uniformly.

For $1/3\le t\le2/3$, the midpoint of $K_t$ and $L$ is $K_{t/2}$.
The refined Brunn--Minkowski inequality of Figalli, Maggi and Pratelli
\cite[Theorem~1]{FMP} gives
$$
 \inf_y |K_t\mathbin{\triangle}(y+\alpha L)|\le C\sqrt{\varepsilon_0},
 \quad \alpha=(|K_t|/|L|)^{1/n}.
$$
Indeed the volume ratio and its reciprocal are bounded, and
$$
 0\le\frac{2|K_{t/2}|^{1/n}}{|K_t|^{1/n}+|L|^{1/n}}-1\le C \varepsilon_0 .
$$
The infimum is attained at zero. The two
intersections for $y$ and $-y$ have equal volume, and their Minkowski
midpoint lies in $K_t\cap\alpha L$. Apply Brunn--Minkowski and use
$\alpha=1+O(\varepsilon_0)$ to get $|K_t\mathbin{\triangle}L|\le C\sqrt{\varepsilon_0}$.

At the point $\rho_t(\theta)\theta$ on $\partial K_t$ with outer
normal $v$, the radial functions satisfy
$$
 t f(v)\le(\rho_t(\theta)-\rho_L(\theta))\langle\theta,v\rangle .
$$
The radial parametrization is uniformly bi-Lipschitz, since it is
$\theta\mapsto\theta/h_{K_t^\circ}(\theta)$ and the polar lies
between $R^{-1}B$ and $r^{-1}B$. The angle factor is positive.
Thus integration and the polar volume formula give
$\int f_+\,dS_t\le C|K_t\mathbin{\triangle}L|$.
The derivative bound controls the negative part as well.
Now use \eqref{eq:comp}.
\end{proof}

\section{The boundary estimate and the level inequality}\label{sec:level}
\subsection{A Sobolev inequality independent of curvature bounds}
Let $M$ be a smooth convex body of positive curvature with the
same radius bounds. On $\partial M$ write $\nu$ for the outer unit
normal, $Q=D\nu$ on the tangent plane, $H=\operatorname{tr}Q$
and $dA$ for area measure. Set $\chi=d/(d-1)$.
\begin{lemma}\label{lem:sob}
Every Lipschitz function $u$ on $\partial M$ satisfies
$$
 \left(\int_{\partial M}|u|^{2\chi}\,dA\right)^{1/\chi}
 \le C\left(\int_{\partial M}u^2\,dA+E_M(u)\right),
 \quad E_M(u)=\int_{\partial M}\langle Q^{-1}\nabla u,\nabla u\rangle\,dA .
$$
Here the gradient is tangential.
\end{lemma}
\begin{proof}
The tangential part $x^T$ of the position vector satisfies
$\operatorname{div}_{\partial M}x^T=d-\langle x,\nu\rangle H$.
For $J=\int_{\partial M}u^2 H\,dA$, integration by parts gives
$$
 rJ\le d\int_{\partial M}u^2\,dA+
 2R\int_{\partial M}|u||\nabla u|\,dA
 \le d\int_{\partial M}u^2\,dA+2R\sqrt{J E_M(u)}.
$$
Indeed $|\nabla u|^2\le H\langle Q^{-1}\nabla u,\nabla u\rangle$.
Thus $J$ and then $\int_{\partial M}|\nabla(u^2)|\,dA$ are bounded
by the right hand side of the lemma. Apply the $W^{1,1}$ Sobolev
inequality on the fixed sphere to $u^2$ pulled back by the radial
parametrization. Its uniform bi-Lipschitz bounds give the result.
For later use, if $U$ is the radial pullback of $u$, the same argument
before the Sobolev embedding gives
\begin{equation}\label{eq:radial}
 \|U^2\|_{W^{1,1}(\sph)}
 \le C\left(\int_{\partial M}u^2\,dA+E_M(u)\right).
\end{equation}
\end{proof}

\subsection{One component of the support difference}
Suppose $\delta>0$. Interchange $K,L$ if needed to have $f(u_*)=\delta$
at some $u_*\in\sph$. Write
$$
 g_t=f/h_t,\quad x_t(u)=\nabla h_t(u)+h_t(u)u.
$$
Thus $x_t(u)$ is the support point of $K_t$ with outer normal $u$.
For $0<a\le b=\min(1/2,1/(4R))$ let $U_a$ be the component of
$\{g_0>a\delta\}$ containing $u_*$. The sets $U_a$ are open and
nested. Define
$$
 m(a)=\mu(U_a),\quad
 D_a=\operatorname{diam}x_0(U_a)+\operatorname{diam}x_1(U_a),\quad
 T_a=\max\{m(a)^{1/\chi},\delta^{d-2}D_a\}.
$$
The following bounds will start and stop our iteration.
\begin{align}
 m(b)&\ge c_0\delta^d,\quad T_b\ge c_0\delta^{d-1},\label{eq:cap}\\
 m(a)&\le C\delta^{-1}\eta^{1/(d+2)}
 \quad (b/2\le a\le b,\ 0<\eta\le1).\label{eq:low}
\end{align}
For \eqref{eq:cap} take $x=x_1(u_*)$,
$x'=(1-\delta/(2R))x$ and $W=\operatorname{conv}(L\cup\{x'\})$.
The point $x'$ is at least $\delta/2$ beyond the supporting plane of
$L$ with normal $u_*$. Thus the ball
$(1-\delta/(8R))x'+(\delta/(8R))rB$ is in $W$ outside this plane.
It follows from Minkowski's first inequality that
$$
 \int(h_W-h_L)\,dS_0
 = n(V(W,L[n-1])-|L|)\ge c(|W|-|L|)\ge c'\delta^n .
$$
The integrand is at most $\delta$, and its positivity set is the
intersection of the sphere with the open convex cone
$\{u:\langle x',u\rangle>h_L(u)\}$. This intersection is connected
by normalized line segments, contains $u_*$ and lies in $U_b$ since
$h_K\ge\langle x,u\rangle>h_L/(1-\delta/(2R))$ there.
Use \eqref{eq:comp} to obtain \eqref{eq:cap}. On $U_a$,
$f>ar\delta$, so Lemma~\ref{lem:start} gives \eqref{eq:low}.
In particular $\delta^{d+1}\le C\eta^{1/(d+2)}$. We may assume
$\delta$ small, since larger values already imply \eqref{eq:main}.

\subsection{An estimate on the interpolating boundaries}
Fix $b/2\le a<a+h\le b$, with $\delta\le c h$ for a sufficiently
small fixed $c$. Define
$$
 \tau=(a+h/2)\delta,\quad
 v_t=\mathbf1_{U_a}(g_t-\tau)_+,\quad
 \varphi_t=h_t v_t,\quad G_a=\min\{1,\delta^{2-d}T_a\}.
$$
We have $g_t=g_0/(1+tg_0)\le g_0$ and $|g_t-g_0|\le C\delta^2$.
The support of $v_t$ stays at distance at least $c' h\delta$
from the complement of $U_a$, by the uniform Lipschitz bound for
$g_0$. Hence $v_t$ is Lipschitz on the whole sphere. Also
$v_t\ge h\delta/4$ on $U_{a+h}$. Let $V_t$ be the function obtained
from $v_t$ by pulling back first by the outer normal on $\partial K_t$
and then by radial parametrization.

\begin{lemma}\label{lem:levels}
For $0<s\le c h\delta$,
\begin{equation}\label{eq:levels}
 \int_0^1\|V_t^2\|_{W^{1,1}(\sph)}\,dt
 \le C\left[\delta^2m(a)+sG_a m(a)+\eta\sqrt{G_a}\,s^{-d/2}\right].
\end{equation}
\end{lemma}
\begin{proof}
First we estimate $\varphi_0$. Since $\nabla f(u_*)=0$,
$x_1(u_*)-x_0(u_*)=\delta u_*$. It follows that
$|\nabla f|\le D_a+\delta$ on $U_a$ by taking tangential components.
There $|\nabla h_L|\le R$. By \eqref{eq:cap}, $\delta\lesssim G_a$,
so the zero extension satisfies
$$
 \|\varphi_0\|_\infty+\mathrm{Lip}(\varphi_0)\le C G_a.
$$
The localization to $U_a$ also preserves a representation by support
functions. Set $A=(1+\tau)L$ and let $Z$ be the closed convex hull of
$A$ and the points $x_1(u)$ with $u\in U_a$, $g_0(u)>\tau$.
Then $\varphi_0=h_Z-h_A$. Indeed for each selected $x_1(u)$ the set
of directions $w$ with $\langle x_1(u),w\rangle>h_A(w)$ is connected,
contains $u$ and lies in $\{g_0>\tau\}$. It is thus contained in $U_a$.
On $U_a$ the required equality follows directly by using the support
point whenever the positive part is nonzero.
Apply Lemma~\ref{lem:cos} to this difference. For the error, both
$\varphi_0$ and $P_s\varphi_0$ vanish outside $U_a$, provided $c$ is
small. Consequently \eqref{eq:comp} gives
\begin{equation}\label{eq:test}
 \left|\int\varphi_0\,d(S_1-S_0)\right|
 \le C\left(sG_a m(a)+\eta\sqrt{G_a}\,s^{-d/2}\right).
\end{equation}

Write $\zeta(z)=(z-\tau)_+$. All integrals on the right of the next
identity are over $U_a$. Differentiate $I(t)=\int\varphi_t\,dS_t$ to obtain
\begin{align}
 I'(t)&=\int h_t\left[n g_t\zeta(g_t)-g_t^2\zeta'(g_t)\right]\,dS_t
 \nonumber\\
 &\quad-\int h_t^2\zeta'(g_t)
       \langle C_t\nabla g_t,\nabla g_t\rangle\,d\sigma .
 \label{eq:var}
\end{align}
To see this, on $U_a$ the derivative of $\varphi_t$ is
$h_t(g_t\zeta(g_t)-g_t^2\zeta'(g_t))$. Contract
$$
 \nabla^2 f+fI
 =g_tA_t+h_t\nabla^2g_t+
 \nabla h_t\otimes\nabla g_t+\nabla g_t\otimes\nabla h_t
$$
with $C_t$ to differentiate the determinant. The cofactor tensor
is divergence free since $A_t$ is Codazzi on the sphere.
Indeed in the alternating expansion of the cofactor, each term
with a differentiated entry vanishes after interchanging the
derivative index and the first index of that entry. Integration by
parts in the Hessian term cancels the last two terms and yields
\eqref{eq:var}. The Lipschitz chain rule gives
$\zeta'=\mathbf1_{\{z>\tau\}}$ in this computation. The integral $I$ is absolutely continuous since its integrand
against $\sigma$ is Lipschitz in $t$ for the fixed smooth pair.
The positive threshold at any direction is met at most once,
so Fubini gives the differentiation formula for almost every $t$.

The first integral in \eqref{eq:var} and the endpoint correction
$\int(\varphi_1-\varphi_0)\,dS_1$ have absolute values at most
$C\delta^2m(a)$, using \eqref{eq:comp} and
$|\partial_t\varphi_t|\le\tau|f|\mathbf1_{\{g_0>\tau\}}$.
Under the Gauss map,
$$
 E_{K_t}(u\circ\nu)=\int\langle C_t\nabla u,\nabla u\rangle\,d\sigma
$$
because $Q=A_t^{-1}$ and $dS_t=\det A_t\,d\sigma$ in normal coordinates.
Apply \eqref{eq:radial} with the function $v_t\circ\nu$ on $\partial K_t$.
Its energy is bounded by $r^{-2}$ times the nonnegative last integral
in \eqref{eq:var}, since $(\zeta')^2=\zeta'$ almost everywhere along
the composition, with derivative taken to be zero at the corner.
Integrating in $t$ and using
$$
 I(1)-I(0)=
 \int\varphi_0\,d(S_1-S_0)+\int(\varphi_1-\varphi_0)\,dS_1
$$
proves \eqref{eq:levels} by \eqref{eq:test}.
\end{proof}

\subsection{The diameter of the contact sets}
We show that the left side of \eqref{eq:levels} is at least
$c h^d\delta^2T_{a+h}$. First, for $1/3\le t\le2/3$, the radial
preimage of $x_t(U_{a+h})$ has area at least $c m(a+h)$ by
\eqref{eq:comp} and the radial bi-Lipschitz bounds. Since $V_t\ge
h\delta/4$ there, the Sobolev inequality on the sphere gives a
lower bound $c(h\delta)^2m(a+h)^{1/\chi}$.

For the other bound we use a path on the boundary. There exists
$t_0\in\{1/2,3/4\}$ for which
$$
 \mathcal R=\{x_{t_0}(u)/|x_{t_0}(u)|:u\in U_{a+h}\}
 \quad\text{satisfies}\quad
 \operatorname{diam}\mathcal R\ge cD_{a+h}.
$$
Indeed the two endpoint maps $x_0,x_1$ are fixed linear combinations
of $x_{1/2},x_{3/4}$, since $x_t$ is affine in $t$. Now use the radial
bi-Lipschitz bounds. The set $\mathcal R$ is path connected, being
the continuous image of an open connected subset of the sphere.

Let $n_t(\theta)$ denote the outer normal at $\rho_t(\theta)\theta$.
Minkowski addition gives concavity of $\rho_t(\theta)$ in $t$, hence
also of its logarithm. Moreover
$$
 \partial_t\log\rho_t(\theta)=g_t(n_t(\theta)).
$$
Indeed $\rho_t(\theta)$ is the minimum of $h_t(u)/\langle u,\theta\rangle$
over $\langle u,\theta\rangle>0$, attained at the unique normal.
The minimizer depends continuously on $(t,\theta)$ by compactness
and uniqueness, as $\langle n_t(\theta),\theta\rangle\ge r/R$.
Testing the difference quotient at its two minimizers gives the formula.

For $\theta\in\mathcal R$ the derivative at $t_0$ is at least
$(a+7h/8)\delta$ since $\delta\le c h$. Thus the secant slope of
$\log\rho_t(\theta)$ from $1/3$ to $t_0$ is at least this large.
The gap of the time parameters is at least $1/6$, and $\log\rho_t$
is uniformly Lipschitz in the direction. For
$|\theta'-\theta|<c_1 h\delta$ the same secant slope at $\theta'$
is at least $(a+3h/4)\delta$ if $c_1$ is small.
For $1/6\le t\le1/3$ the derivative at $(t,\theta')$ is at least
this slope. Its normal belongs to $U_a$. To see this, follow the
normal from $(t_0,\theta)$ to $(t,\theta)$, then to $(t,\theta')$
along a short arc. On the first part concavity gives the derivative
bound and on the second part the secant estimate applies throughout.
Since $g_0\ge g_t$, the path stays in the component under consideration.
Consequently
$$
 V_t\ge h\delta/4 \quad\text{on the } c_1 h\delta
 \text{ neighborhood of }\mathcal R,\quad 1/6\le t\le1/3.
$$

For clarity, if a Lipschitz function $w$ is at least $A>0$ in a
$\rho$ neighborhood of a path connected subset $F\subset S^d$,
$0<\rho<1/100$, then
$$
 \|w\|_{W^{1,1}(S^d)}\ge c_d A\rho^{d-2}\operatorname{diam}F.
$$
Write $D_0=\operatorname{diam}F>0$. Follow a path joining two points
of $F$ at least $D_0/2$ apart until its first chordal displacement
$D_0/8$ from the initial point. Use orthogonal projection to the tangent
plane at this initial point in the cap of chordal radius $1/2$, multiplying
$w$ by a smooth cutoff equal to one up to radius $1/3$. The resulting
compactly supported function on $\R^d$ has $W^{1,1}$ norm at most a
fixed multiple of the original norm. The projected path covers an
interval of length at least $cD_0$ in the direction of its endpoint
displacement. In each perpendicular slice over this interval the
function is at least $A$ on a ball of radius $c\rho$. Apply the
homogeneous $W^{1,1}$ Sobolev inequality in $\R^{d-1}$ on each slice
and integrate. For $d=2$ the total variation on a line bounds the
supremum. This proves the estimate with constants independent of $D_0$.

Apply this to $V_t^2$ and integrate in time. The diameter contribution
is at least $c(h\delta)^dD_{a+h}$. Combining the two lower bounds with
Lemma~\ref{lem:levels} and using $h\le1$, we obtain
\begin{equation}\label{eq:both}
 h^dT_{a+h}\le C\left[m(a)+
 \delta^{-2}\left(sG_a m(a)+\eta\sqrt{G_a}\,s^{-d/2}\right)\right].
\end{equation}

\section{The choice of smoothing scales}\label{sec:iter}
\subsection{Halving the two bounds together}
Set
$$
 k=\frac{d-2}{2(d-1)},\quad
 E=d+2+(d-2)k=\frac{d(3d-2)}{2(d-1)}=\alpha_n^{-1},\quad
 P=d+\frac{d^2}{2}.
$$
Suppose that $\eta\le\epsilon\delta^E$ with $0<\epsilon<1$ small.
We derive a contradiction for all sufficiently small $\delta>0$.
By \eqref{eq:low}, $m(b/2)\le C\epsilon^{1/(d+2)}$ since $E\ge d+2$.
Apply \eqref{eq:both} at $a=b/2$ with $h=b/8$, $s=\delta^2$. Then
$G_a\le1$ and $\eta\delta^{-d-2}\le\epsilon$, so
\begin{equation}\label{eq:first}
 T_{5b/8}\le C\epsilon^{1/(d+2)}.
\end{equation}

Fix $5b/8\le a<a+h\le b$, $\delta\le ch$, and abbreviate
$T=T_a$, $G=G_a$, $M=T^\chi$, $T_*=\delta^{d-2}$.
Thus $m(a)\le M$ and $G=\min(1,T/T_*)$.
Choose a small constant $c_2>0$ and set
$$
 s=\min\left\{ch\delta,\frac{c_2 h^d\delta^2 T}{GM}\right\}.
$$
If $T_{a+h}\ge T/2$, the term $CsGm(a)/\delta^2$ in
\eqref{eq:both} can be absorbed, since it is at most $Cc_2 h^dT$.
Division by $h^dT$ gives
\begin{equation}\label{eq:rec}
 1\le C h^{-d}T^{1/(d-1)}
   + C\epsilon h^{-P}\left(\delta^{1/(2(d-1))}+
             \Psi(T/T_*)\right),
 \quad
 \Psi(y)=\begin{cases}
 y^{(d+1)/2-k},&0<y\le1,\\
 y^{-k},&y>1.
 \end{cases}
\end{equation}
Indeed for the second radius the brightness term after division is
at most
$$
 C\epsilon h^{-P}\delta^{E-d-2}G^{(d+1)/2}T^{-k}
 =C\epsilon h^{-P}\Psi(T/T_*),
$$
using $M/T=T^{1/(d-1)}$ and $E-d-2=(d-2)k$. For the first radius
it is bounded by
$$
 C\epsilon h^{-3d/2}\delta^{E-2-d/2}\frac{\sqrt G}{T}
 \le C'\epsilon h^{-P}\delta^{1/(2(d-1))}.
$$
Here $\sqrt G/T\le(T T_*)^{-1/2}$, $T\ge c_0\delta^{d-1}$ by
\eqref{eq:cap}, and $E-(3d+1)/2=1/(2(d-1))$.

\subsection{Summability across the transition scale}
Start at $a_0=5b/8$. Given $a_i$, write $T_i=T_{a_i}$ and choose
\begin{equation}\label{eq:increments}
 h_i=A\left[\delta+T_i^{1/(d(d-1))}
 +\epsilon^{1/P}\left(\delta^{1/(2P(d-1))}+
                 \Psi(T_i/T_*)^{1/P}\right)\right],\quad
 a_{i+1}=a_i+h_i .
\end{equation}
Choose $A$ large enough that $\delta\le ch_i$ and the right hand
side of \eqref{eq:rec} is less than one. This is possible since
the two contributions are at most $CA^{-d}$ and $2CA^{-P}$.
Therefore $T_{i+1}<T_i/2$ whenever $a_{i+1}\le b$.

Suppose the first $i$ steps have been made. The bound
$c_0\delta^{d-1}\le T_i\le2^{-i}T_0$ gives
$i\le C(1+|\log\delta|)$, by \eqref{eq:first}. Include the proposed
step $h_i$ in the sum of the increments. The contributions of
$T_j^{1/(d(d-1))}$ sum to at most $C T_0^{1/(d(d-1))}$ before the
factor $A$. For $d>2$ the terms $\Psi(T_j/T_*)^{1/P}$ have bounded sum
uniformly in $\delta$. Sum backwards from the last ratio above one
using $k>0$, and forwards from the first ratio at most one using
$(d+1)/2-k>0$. Each sum is geometric. For $d=2$, $T_*=1$ and
$T_0<1$ for small $\epsilon$, so only the second sum occurs.
Thus
$$
 \sum_{j=0}^i h_j\le C A\left[T_0^{1/(d(d-1))}+
  \epsilon^{1/P}+(1+|\log\delta|)
  \left(\delta+\delta^{1/(2P(d-1))}\right)\right].
$$
Choose $\epsilon$ small using \eqref{eq:first}, then $\delta$ small,
so this is less than $3b/8$. Every proposed step can now be made,
contradicting the positive lower bound for $T_i$. This proves
\eqref{eq:main} for smooth bodies, including the power $1/4$ when $n=3$.

The estimates extend to arbitrary symmetric bodies by averaging
the support functions against smooth approximate identities on
the rotation group and adding small balls. This ensures positive
curvature and preserves fixed, slightly relaxed radius bounds.
The bodies converge in Hausdorff distance and their projections
have uniformly converging volumes by comparison with small dilates.
Uniqueness at $\eta=0$ also follows from injectivity of the cosine
transform on even measures and Minkowski uniqueness \cite{Sch}.

\section{The two original distances}\label{sec:metrics}
\subsection{Changing representatives}
The covariance formula is
$$
 \Pi(TK)=\Phi(T)\Pi K,\quad
 \Phi(T)=|\det T|T^{-\mathsf t}.
$$
It follows, for example, by transforming the directional derivative
of volume under addition of a segment. The map $\Phi$ is onto,
with preimage $|\det S|^{1/(n-1)}S^{-\mathsf t}$ for $S$.
Thus changing both bodies by the same $T$ preserves the two
distances in \eqref{eq:D}.

Suppose $t=D(\Pi K,\Pi L)\le1$. Place $K$ in John's position
$B\subset K\subset\sqrt n B$ by a common transformation.
Then both projection bodies are between balls of radii depending
only on $n$. If $E\subset L\subset\sqrt n E$ is the John ellipsoid
comparison for $L$, the same type of radius bounds hold for $\Pi E$.
For semiaxes $a_i$ of $E$, the semiaxes of $\Pi E$ are
$\kappa_{n-1}\prod_{j\ne i}a_j$ by covariance, where $\kappa_k$
is the volume of the $k$-dimensional unit ball. Multiplying all these
products and then dividing shows that each $a_i$ is bounded above
and away from zero by dimensional constants. Theorem~\ref{thm:L2}
now applies with $D(K,L)\le C_n\delta$ and $\eta\le C_n t$.
This proves \eqref{eq:D} with $\gamma=\alpha_n$.

When $\widetilde D(\Pi K,\Pi L)<1$, approximate its infimum
by changing the representative of $\Pi K$ and lift that change
using surjectivity of $\Phi$. Apply \eqref{eq:D} and pass to the limit.
When $\widetilde D(\Pi K,\Pi L)\ge1$ the universal bound
$\widetilde D(K,L)\le(\log n)/2$ follows by placing each body
separately between $B$ and $\sqrt n B$. This argument transfers
every admissible exponent of \eqref{eq:D} to \eqref{eq:tilde}.

\subsection{The truncated cube}
Let $Q=[-1,1]^n$ and $Q_s=Q\cap\{|\sum x_i|\le n-s\}$ for $0<s<1$.
The two opposite corner cuts give
$$
 b_{Q_s}(v)-b_Q(v)
 =\frac{s^{n-1}}{(n-1)!}\left(\left|\sum v_i\right|-\sum |v_i|\right),
$$
by Cauchy's formula, as recorded in \cite{Sheet}. Hence
$D(\Pi Q_s,\Pi Q)=O_n(s^{n-1})$.

If $\widetilde D(Q,Q_s)=o(s)$ along a sequence tending to zero,
choose $T_s$ with $D(T_s Q,Q_s)=o(s)$. The maps and their inverses
are uniformly bounded. After taking a subsequence and composing
on the right with the inverse of the limiting automorphism of $Q$,
assume $T_s\to I$. For $v=(1,2,\ldots,2)$ and $w=(2,1,2,\ldots,2)$,
the support of $T_s Q$ is additive on this pair for small $s$,
since the two transpose images have positive coordinates.
For any strictly positive vector $u$,
$$
 h_{Q_s}(u)=\sum u_i-s\min u_i .
$$
Thus $h_{Q_s}(v)+h_{Q_s}(w)-h_{Q_s}(v+w)=s$,
contradicting the $o(s)$ support difference on these three vectors.
This proves the upper bound in Theorem~\ref{thm:order}.

\section{An obstruction for integral data}\label{sec:ridge}
\begin{proposition}\label{prop:edge}
For any $n\ge3$ and $0<r<R$ there are pairs $K_s,L_s$ between
$rB$ and $RB$ with $\dist(K_s,L_s)$ comparable to $s$ and
$$
 c\,s^{n-1+1/l}\le\|b_{K_s}-b_{L_s}\|_{L^l(\sigma)}
 \le C\,s^{n-1+1/l}\quad (1\le l\le\infty),
$$
where the constants may depend also on $l$.
In particular the power for $L^2$ data cannot exceed $2/(2n-1)$.
\end{proposition}
\begin{proof}
First work in the cube and write $x\in\R^d$, $t\in\R$.
For an even positive convex function $a$ on $[-1,1]$ set
$$
 Q_s(a)=[-1,1]^n\cap\left\{(x,t):\left|\sum_{i=1}^d x_i\right|
 \le d-sa(t)\right\}.
$$
Choose $a(t)=1+|t|$ and $b(t)=c+(2-c)t^2$ with $1<c<2$ so that
$\int_{-1}^1 a^{d-1}=\int_{-1}^1 b^{d-1}$.
Such a $c$ exists by strict monotonicity and comparison at $1$ and
$2$. Both endpoints have value $2$ for both functions.
Let $K_s=Q_s(a)$ and $L_s=Q_s(b)$. Both contain
$(1-2s/d)Q$ and the support values at $(1,\ldots,1,0)$ differ by
$s(c-1)$, proving the distance comparison.

For a unit vector $(u,w)$ write $U=\sum_{i=1}^d u_i$.
The faces at $t=\pm1$ coincide. On each old side face the removed
area at level $t$ is $(sa(t))^{d-1}/(d-1)!$ for the first profile
and the analogous quantity for the second. Thus the total removed
areas agree. Parametrizing
the new positive face by $x_1,\ldots,x_{d-1},t$ gives the area
vector $(1,\ldots,1,sa'(t))$ times parameter measure.
The slice of the parameter domain has volume
$(sa(t))^{d-1}/(d-1)!$ for small $s$. The opposite face gives the
same contribution. Hence
$$
 b_{K_s}(u,w)-b_{L_s}(u,w)
 =\frac{s^{d-1}}{(d-1)!}\int_{-1}^1
 \left[a^{d-1}|U+sa'w|-b^{d-1}|U+sb'w|\right]\,dt .
$$
For $|U|>2s|w|$ this vanishes by the integral condition and evenness.
The remaining strip has area $O_n(s)$ and the difference is
$O_n(s^d)$. At $U=0$ the integral equals
$2s|w|(c^d-1)/d$. It is uniformly Lipschitz in $U$. Thus on
$|w|\ge1/2$, $|U|\le c_n s$ for sufficiently small $c_n>0$,
the difference has magnitude at least $c'_n s^d$.
This substrip has area at least $c''_n s$ by slicing perpendicular
to $(1,\ldots,1,0)$. The norm bounds follow.

To prescribe $r,R$, choose $r<R_0<R$ and $\ell>0$ with
$R_0^2+\ell^2<R^2$. Take linearly independent unit vectors $v_i$ in $\R^d$
sufficiently close to $e_1$ that $h_i=R_0\langle v_i,e_1\rangle>r$.
For physical coordinates $(y,z)$ use $x_i=\langle v_i,y\rangle/h_i$
and $t=z/\ell$. Extend both profiles by $2|t|$ outside $[-1,1]$,
preserving convexity. Intersect $RB$ with $|x_i|\le1$ for all $i$
and impose the respective cuts on $|\sum x_i|$ as above.
For small $s$ these bodies contain $rB$ since each $|x_i|$ on $rB$ is at most $r/h_i<1$ and
the profiles are bounded on $[-R/\ell,R/\ell]$.
In $|t|\le1$ the cuts affect only $O(s)$ neighborhoods of
$y=\pm R_0e_1$, entirely inside the outer ball. Outside this slab
the bodies coincide. Thus in $(x,t)$ coordinates the surface area
measure difference is exactly the one just computed, since the two
end faces of the cube canceled. The support difference in the direction
of $\sum x_i$ is unchanged. The Hausdorff upper bound follows
by shrinking the common uncut body by $1-O(s)$, since $t$ is bounded.
For a fixed invertible map $T$, covariance gives
$$
 b_{TK}(v)=|\det T|\,|T^{-1}v|\,
 b_K(T^{-1}v/|T^{-1}v|).
$$
The directional map and its inverse have bounded Jacobians, so
returning to physical coordinates changes the bounds only by fixed
factors.
\end{proof}

\medskip
\Needspace{20\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}